%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{The sharp snowflake exponent for Wasserstein spaces}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

%% file: preamble.tex
\usepackage{amsmath}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

%% file: abstract.tex
Which powers of distance allow every finite metric space to
embed with bounded distortion into the $p$-Wasserstein space
over $\mathbb R^3$? Andoni, Naor and Neiman proved that $1/p$
suffices for $1<p<\infty$ and conjectured that $1/2$ suffices
for $p>2$. We disprove this conjecture. The largest universal
power is $1/p$ for every $1<p<\infty$.

For bounded-degree regular expanders on $n$ vertices, the least distortion
at power $1/p\le\alpha\le1$ has order
$\max\{1,(\log(en)/p)^{\alpha-1/p}\}$ uniformly in both
parameters. For fixed $p>2$, some such families require and
admit Euclidean ground dimension of order $\log n$ to embed
their square roots with bounded distortion.

The obstruction holds over every doubling ground space.
On an expander, the mean $p$th power of Wasserstein distance
on independent vertex pairs is at most $C\log(en)$ times the
mean on edges, for fixed $p$, spectral gap and doubling bound.
We route mass on nested nets. A flow can pass through a point
more often than the two measures can pay for. We reserve common
mass in advance and cut the paths at a rate that never exceeds
this reserve. The same estimate gives
the sharp power $r/p$ for embedding the $r$-Wasserstein space
over $\mathbb R^3$ into a $p$-Wasserstein space over some
finite-dimensional Euclidean space when $1<r<p$.

%% file: manuscript.tex
\section{Which powers of distance are universal?}

Consider a bounded degree expander on $n$ vertices with
edges of length one. A typical distance has order $\log n$.
Taking the square root or the cube root leaves the edges
unchanged. Can we represent either of the resulting metrics
by probability measures on three-dimensional space with
bounded distortion?

For $p=3$, Andoni, Naor and Neiman~\cite[Theorem~1]{ann}
showed that the cube root always suffices. They asked
whether, for fixed $p>2$, there is a constant $C_p$ such that the
square root of \emph{every} finite metric embeds with
distortion at most $C_p$ in the $p$-Wasserstein space over
$\mathbb R^3$, and conjectured an affirmative answer~\cite[Question~23, equation~(52)]{ann}.
On our expanders, when $p=3$ the square root costs a factor
of order $(\log n)^{1/6}$. More generally the cost grows
like $(\log n)^{1/2-1/p}$ for every fixed $p>2$.

Zolotov~\cite[Corollaries~3 and~4]{zolotov} had already
proved the obstruction above the square root and the
related Markov type estimates. The interval from $1/p$ to
$1/2$ requires another argument. Think of each edge of the
expander as a plan for moving one measure to another.
Following the plans for $k$ steps may multiply the $p$th
power of the cost by $k^p$. On average, for fixed $p$ and
a fixed doubling bound, we pay only order $\log n$ to
compare two independent vertices. The key is that we can
choose where one shipment stops and another begins.

The general obstruction uses only a bound on the number
of well-separated points in a ball. For a sharper dependence
on this bound we also use Hilbert space geometry. We use
Friedman's expander theorem~\cite{friedman} and, when changing
the transport exponent, the near-isometric snowflake theorem
of Gottlieb and Krauthgamer~\cite[Theorem~1.2]{gk}.

Two constructions test the scope of the obstruction. For
fixed $p>2$, the square roots of some bounded degree
expanders require and admit ground dimension of order
$\log n$ at bounded distortion. We combine binary quotients
as in Khot and Naor~\cite[Section~3]{kn} with high-girth
graphs of Lubotzky, Phillips and Sarnak~\cite{lps}.
Finally we return to dimension three and let $p$ grow with
$n$. A variable subdivision of the transport paths gives
matching distortion bounds for expanders. We leave open
the sharp worst distortion over all finite metrics above
the universal power.

\input{sections/claim}

\input{sections/proof}

\section*{Contributions and review}
The author directed the research. OpenAI Codex developed
the mathematical arguments and wrote the manuscript.
AI systems reviewed the proofs and exposition.
Independent human mathematical review is pending.

%% file: sections/claim.tex
\subsection{How much can an expander spread measures?}\label{how-much-can-an-expander-spread-measures}

Point masses on the real line can travel a distance \(k\) in \(k\) unit steps. More generally, if vertices carry probability measures, moving along a path of \(k\) unit steps costs at most \(k\) in Wasserstein distance. Could one pay \(k\) in the \(p\)th power of the distance instead? The point masses rule this out on paths for \(p>1\). On an expander the answer is yes on average, with \(k\) of order \(\log n\), provided the underlying space is doubling.

Let \((X,d)\) be a metric space and let \(\mathcal P_p(X)\) consist of Borel probability measures with finite \(p\)th moment. Write \(W_p(\mu,\nu)^p\) for the infimum of the expected \(p\)th power of \(d\) over couplings of \(\mu\) and \(\nu\). The space \(X\) is \(K\)-doubling if every ball is covered by at most \(K\) balls of half the radius.

\begin{statementblock}{Theorem}{spread}{Expander inequality}

Fix \(1\le p<\infty\) and \(0<\gamma\le1\). Let \(P\) be a finite lazy reversible Markov chain with positive stationary law \(\pi\) and spectral gap at least \(\gamma\). For measures \(\mu_i\in\mathcal P_p(X)\) on a \(K\)-doubling space, let \(D\) be the first positive integer for which every row of \(P^D\) is within \(1/4\) of \(\pi\) in total variation. Put

\[ m=\min\{D,p\log(eK)/\gamma\},\qquad
 E=\mathbb E_{\pi P} W_p(\mu_i,\mu_j)^p .\]

Here \(\pi P\) denotes the law of a stationary step. Then

\[   \big(\mathbb E_{\pi\otimes\pi} W_p(\mu_i,\mu_j)^p\big)^{1/p}
        \le C D^{1/p}m^{1-1/p} E^{1/p}.                           \tag{1}\]

If \(p\ge2\) and \(X\) is a subset of Hilbert space, one can replace \(m^{1-1/p}\) by \(\sqrt p\,m^{1/2-1/p}\). The constant is absolute. No bound on the number, separation or diameter of atoms enters the constant.

\prooflink{spread}{Completion}\end{statementblock}

%% file: sections/proof.tex
\section{Consequence for snowflakes}\label{sec:1}

For a metric space \((M,d_M)\) and \(0<\alpha\le1\), its \(\alpha\)-snowflake has distances \(d_M^\alpha\). An embedding has distortion at most \(A\) if after one rescaling all image distances lie between the original distances and \(A\) times those distances.

\begin{statementblock}{Corollary}{powers}{Distortion of graph snowflakes}

For every sufficiently large \(n\) there is an \(n\)-point graph metric such that for all \(1<p<\infty\) and \(1/p<\alpha\le1\) its \(\alpha\)-snowflake requires distortion at least

\[             c_{p,K}(\log n)^{\alpha-1/p}\]

in \(\mathcal P_p(X)\) for every \(K\)-doubling \(X\).

\end{statementblock}

\begin{namedproof}{Corollary}{powers}{Proof}

Indeed take a bounded degree regular expander with a uniformly positive gap and uniform stationary law. One can use the permutation model with degree eight in \href{https://arxiv.org/pdf/cs/0405020\#page=2}{Friedman\textquotesingle s first theorem}. Make the walk lazy. We have \(D\le C\log n\). Indeed the error in the density \(P^h(i,j)/\pi_j\) relative to one is at most \(e^{-\gamma h}/\sqrt{\pi_i\pi_j}\) by applying spectral contraction to centered point indicators. The degree is bounded by a fixed constant, so balls of radius \(c\log n\) contain fewer than half the vertices for small absolute \(c\). For a noncontracting embedding of distortion \(A\), the left side of (1) is at least \((c\log n)^\alpha/2\) while \(E^{1/p}\le A\). This proves the claim.\end{namedproof}

On these graphs the power of \(\log n\) is sharp for \(\mathcal P_p(\mathbb R^3)\). Indeed \href{https://arxiv.org/pdf/1509.08677\#page=2}{Andoni, Naor and Neiman} embed every finite metric raised to \(1/p\) with distortion arbitrarily close to one. The graph diameter is \(O(\log n)\) by the same density estimate. All positive graph distances are at least one. Changing from power \(1/p\) to \(\alpha\) therefore costs at most an additional factor \(O((\log n)^{\alpha-1/p})\). For \(\alpha\le 1/p\) apply their theorem to the metric with distances raised to \(p\alpha\).

Their second theorem gives the sharp obstruction for \(1<p\le2\). For \(p>2\) their exponent \(\alpha+1/p-1\) on the logarithm becomes \(\alpha-1/p\) in Corollary \ref{thm:powers}. At \(\alpha=1/2\) this refutes (52) in their \href{https://smf.emath.fr/system/files/2017-08/ens_ann-sc_51_657-700.pdf\#page=23}{Question 23} for every \(p>2\). For \(\alpha>1/2\) it strengthens (53), proved previously by \href{https://arxiv.org/pdf/1610.04886v4\#page=3}{Zolotov}. His lower exponent on the logarithm was \(\alpha-1/2\). In particular, for \(p>2\) and every doubling \(X\) there is no bi-Lipschitz embedding of \(\mathcal P_2(\mathbb R^3)\) into \(\mathcal P_p(X)\). The source admits the square roots of all finite metrics with distortion arbitrarily close to one by the result at exponent two.

\subsection{Why a flow needs two estimates}\label{why-a-flow-needs-two-estimates}

For the proof of (1) take finitely supported measures. Indeed doubling gives finite nets on bounded sets. Moving the tails to a fixed point and then rounding on larger and larger balls gives convergence in \(W_p\) by the moment assumption. More explicitly, push a coupling to the finite sets or lift it by independent sampling from the corresponding cells. In either direction the change in root mean \(p\)th power distance is at most the sum of the two rounding errors by Minkowski. Thus (1) passes to the limit. Use \(X\) below for the finite union of supports and \(\rho=\sum_i\pi_i\mu_i\). All packing bounds follow in the original space. The singleton case is trivial. Throughout the proof \(C\) denotes a variable absolute constant. All constants in packing exponents are absolute.

Take a block of \(k=\lceil C_*p\log(eK)/\gamma\rceil\) steps for a sufficiently large absolute \(C_*\). Put \(Q=P^k\), \(\xi=e^{-\gamma k}\) and

\[ E_k=\mathbb E_{\pi Q}W_p(\mu_i,\mu_j)^p .\]

The restriction of \(Q\) to mean-zero functions has \(L_2(\pi)\) norm at most \(\xi\) because laziness makes the spectrum nonnegative. We will show

\[ \mathbb E_{\pi\otimes\pi} W_p(\mu_i,\mu_j)^p
               \le C^p (D/k)E_k\qquad(k\le D).\]

A block must be long enough to compensate for the number of neighbors in a net. The gain is that a typical pair can now be compared at the cost of \(D/k\) blocks in the \(p\)th power of distance. We give the short-walk estimates for \(E_k\) and handle \(k>D\) at the end. Until then assume \(k\le D\).

First move each \(\mu_i\) locally to a measure between \(c\rho\) and \(A\rho\). Both \(1/c\) and \(A\) can grow polynomially in \(K\), but the average cost must be at most \(C^p E_k\) independently of \(K\). The spectral gap then turns movements between neighbors into a flow. Charging the \(p\)th power of each move length times the mass moved gives mean cost at most \(C^p(D/k)E_k\).

This alone would allow one unit of flow to travel through \(k\) consecutive points with almost no mass at them. Joining the steps could then cost \(k^p\) again. We also control how much distance the flow sends through each point per unit of \(\rho\) there. That estimate lets us stop paths at exactly the required rate.

\section{Spreading a measure near its original points}\label{sec:2}

\begin{statementblock}{Lemma}{density}{A common density bound}

There are probability measures \(\nu_i\) on \(X\) such that for some \(A,1/c\le(eK)^C\) with an absolute exponent,

\[              c\rho\le\nu_i\le A\rho,\qquad
              \mathbb E_\pi W_p(\mu_i,\nu_i)^p\le C^p E_k .       \tag{2}\]

\end{statementblock}

\begin{namedproof}{Lemma}{density}{Proof}

For each ordered pair \(i,j\) choose an optimal coupling \(\kappa_{ij}\) between \(\mu_i\) and \(\mu_j\), using transposes on reversed edges and the identity for holds. Sample \((i,j)\) with law \(\pi Q\) and then \((U,V)\) with law \(\kappa_{ij}\). Put \(Z=d(U,V)\), so \(\mathbb E Z^p=E_k\).

\textbf{Excess in a ball.} At radius \(r>0\) take a maximal \(r/8\)-separated net. Assign each point to a nearest center, breaking ties arbitrarily. For a center \(z\) let \(B_0\) be its assigned cell. Starting from radius \(r/8\), increase the radius by \(\delta_t=2^{-t}r/16\) at step \(t\ge0\), taking the entire closed ball \(B_{t+1}\) at the new radius. All sets stay in \(B_*=B(z,r/4)\). The cells are disjoint. The larger balls overlap at most \(b\) times for a common \(1\le b\le K^C\) valid at every radius, by packing.

For \(u\ge2\rho(B_*)\), the sets \(S_t=\{i:\mu_i(B_t)>u\}\) have \(\pi\)-mass at most \(1/2\). By the spectral bound on \(Q\),

\[ \Pr(i\in S_t,j\in S_{t+1})
 \le \pi(S_t)/2+\xi\sqrt{\pi(S_t)\pi(S_{t+1})}.\]

Bound the last term by \(\pi(S_t)/4+\xi^2\pi(S_{t+1})\). With \(\theta=4\xi^2\), this gives

\[ \pi(S_t)\le4\Pr(i\in S_t,j\notin S_{t+1})+\theta\pi(S_{t+1}).\]

Integrate over \(u\) above the stated threshold. The integral of the crossing probability is at most \(\mathbb E(\mu_i(B_t)-\mu_j(B_{t+1}))_+\). Any excess must move farther than \(\delta_t\) by the choice of the larger ball. Iteration, with \(\theta<1\), gives

\[ \mathbb E_\pi(\mu_i(B_0)-2\rho(B_*))_+
 \le4\sum_{t\ge0}\theta^t\Pr(U\in B_t,\ Z>\delta_t).             \tag{3}\]

\textbf{Two transport problems.} For positive measures \(\lambda,\eta\) with \(\lambda(X)\le\eta(X)\), the minimum integrated \(p\)th power cost of moving all of \(\lambda\) into a submeasure of \(\eta\) is

\[ \sup_{h\ge0}\left(\int g^p\,d\lambda-\int h\,d\eta\right),
 \quad g(x)^p=\min_y\{d(x,y)^p+h(y)\}.\]

This is finite linear programming duality. The function \(h\) prices the upper bounds on column sums, and the best row prices are the displayed minima. The function \(g\) is \(1\)-Lipschitz by the triangle inequality in \(\ell_p^2\).

We use a separate price \(h_i\) at each label, with corresponding \(g_i\). Retain a center at label \(i\) if its cell meets \(\{g_i>r\}\). Every point in its larger ball \(B_*\) is then within \(r/2\) of such a witness, so throughout \(B_*\)

\[                g_i>r/2,\quad h_i>r^p/2 .\]

The second inequality follows directly from the minimum.

\textbf{Upper density.} At the retained centers use \(\mu_i(B_0)\le2\rho(B_*)+(\mu_i(B_0)-2\rho(B_*))_+\). Drop the restriction on centers in the excess terms before averaging over labels. Since the cells are disjoint, (3) yields

\[\begin{aligned}
 \mathbb E_\pi\mu_i\{g_i>r\}
 &\le 2b\,\mathbb E_\pi\rho\{h_i>r^p/2\}+4\Pr(Z>\delta_0)\\
 &\quad+4b\sum_{t\ge1}\theta^t\Pr(Z>\delta_t).
\end{aligned}\]

Integrate against \(p r^{p-1}\,dr\). The result is

\[ \mathbb E_\pi\int g_i^p\,d\mu_i
 \le 4b\,\mathbb E_\pi\int h_i\,d\rho
   +4\cdot16^p\left(1+b\sum_{t\ge1}(2^p\theta)^t\right)E_k.       \tag{4}\]

The parenthesis is at most two by our choice of \(k\). The first cell partition matters here. Overlap in the error term only starts after a factor of \(\theta\). Taking suprema over prices proves that \(\mu_i\) can be moved into \(4b\rho\) at average cost at most \(C^p E_k\).

\textbf{Lower density.} We want to send a small fixed fraction \(c\rho\) into \(\mu_i\). This time a cell matters if it has too little mass nearby at label \(i\). Write

\[ a=\rho(B_0),\quad a'=\rho(B_*),\qquad
 L=4b\,2^p,\quad e_z=\mathbb E_\pi(\mu_i(B_0)-2a')_+ .\]

Use the same retained centers. We bound the contribution of \(a\) to \(\mathbb E_\pi\rho\{g_i>r\}\) by three cases.

\begin{itemize}
\tightlist
\item
  For \(a'>La\), sum \(a\le a'/L\) on retained centers. The result is at most \((b/L)\mathbb E_\pi\rho\{g_i>r/2\}\). After integration this costs one quarter of the left side.
\item
  If \(e_z\ge a/4\), pay \(4e_z\) even when the center is not retained. Summing (3) and integrating costs at most \(C^p E_k\), just as in (4).
\item
  Otherwise \(a'\le La\) and \(e_z<a/4\). At least a fraction \(1/(4L)\) of labels by \(\pi\) have \(\mu_i(B_0)\ge a/4\). Indeed truncate \(\mu_i(B_0)\) at \(2a'\). Its mean is at least \(3a/4\), and the part below \(a/4\) contributes at most \(a/4\).
\end{itemize}

In the last case start with \(U_0=B_*\) and shrink the radius by \(\delta_t\) at step \(t\), producing \(U_{t+1}\). Every \(U_t\) contains \(B_0\). For \(0<u<a/4\) put

\[ s_t=\pi\{i:\mu_i(U_t)\ge u\},\qquad
 \ell_t=\Pr\big(\mu_i(U_{t+1})\ge u>\mu_j(U_t)\big)\]

under the stationary \(Q\) step. By spectral contraction,

\[ \ell_t\ge s_{t+1}(1-s_t)
        -\xi\sqrt{s_{t+1}(1-s_{t+1})(1-s_t)} .\]

As \(s_{t+1}\ge1/(4L)\), bounding the square root term by half the first term plus \(\xi^2(1-s_{t+1})/2\) gives

\[ 1-s_t\le8L\ell_t+4L\xi^2(1-s_{t+1}).\]

The \(\delta_t\)-neighborhood of \(U_{t+1}\) lies in \(U_t\). Iterating and integrating in \(u\) as for (3) proves

\[ \mathbb E_\pi(a/4-\mu_i(B_*))_+
 \le8L\sum_{t\ge0}(4L\xi^2)^t\Pr(U\in B_*,\ Z>\delta_t).\]

Here \(U\) is the first coupled point. On retained centers in this last case bound \(a\) by \(4\mu_i(B_*)\) plus four times the deficit. Summing, the mass term is at most \(4b\,\mathbb E_\pi\mu_i\{h_i>r^p/2\}\). The deficits, even summed without the retention requirement and integrated in \(r\), cost at most

\[        32Lb\,16^p\sum_{t\ge0}(2^p4L\xi^2)^t E_k
        \le C^p b^2 E_k .\]

Indeed \(2^p4L\xi^2\le1/2\) by taking the constant in \(k\) large enough. Combining the cases and absorbing the quarter,

\[ \mathbb E_\pi\int g_i^p\,d\rho
 \le 16b\,\mathbb E_\pi\int h_i\,d\mu_i + C^p b^2 E_k.\]

Take \(c=1/(16b^2)\). Duality now sends \(c\rho\) into \(\mu_i\) at average cost at most \(C^p E_k\). Reverse this plan on the submeasure it reaches. Move the rest using the corresponding fraction of each row of the upper density plan. The combined target \(\nu_i\) lies between \(c\rho\) and \((4b+c)\rho\), proving (2).\end{namedproof}

\section{From edge couplings to a flow for each label}\label{sec:3}

A flow below consists of nonnegative masses assigned to directed moves. Its divergence is the mass leaving minus the mass arriving at each point. Each move has a dyadic scale \(r\) and length at most \(C r\). Write \(q_{ir}(x)\) for the mass of moves of scale \(r\) leaving \(x\) in flow \(i\), divided by \(\rho(x)\). We seek two estimates, one linear in the mass and one controlling high traffic.

\begin{statementblock}{Lemma}{flow}{Two estimates for one flow}

Write \(\sigma_i=(Q\nu)_i=\sum_j Q(i,j)\nu_j\) and \(\bar\nu=\sum_i\pi_i\nu_i\). There are flows of divergence \(\sigma_i-\bar\nu\) on \(X\) such that

\[ \begin{aligned}
 \mathbb E_\pi\int\sum_r r^p q_{ir}\,d\rho &\le C^p (D/k) E_k,\\
 \mathbb E_\pi\int\sum_r r^p q_{ir}^{2p}\,d\rho &\le c^{2p} E_k .
 \end{aligned}                                                     \tag{5}\]

\end{statementblock}

\begin{namedproof}{Lemma}{flow}{Proof}

\textbf{A common graph for all movements.} Assume \(X\) has at least two points. Use dyadic radii from one below the minimum separation to one above the diameter. At the bottom level take the points themselves. At each subsequent level take a maximal \(r\)-separated subset of the preceding net, and give every child a nearest parent. The cell \(C_v\) of points descending from a vertex \(v\) at level \(r\) lies within \(2r\) of its center, by summing the parent distances. Vertices at distinct levels are distinct even if their centers agree. Join children to parents, and join centers at the same level within distance \(5r\). All degrees are bounded in terms of \(K\) by packing.

Route a nonzero move from \(x\) to \(y\) up to the first level \(r\ge d(x,y)\), across between the two ancestors if distinct, and down to \(y\). Their centers are within \(5r\) by the cell bound. A visit to any vertex is charged to an endpoint in its cell. The sum of the \(p\)th powers of the levels visited, counting repetitions, is at most \(C^p d(x,y)^p\) by geometric summation. For example, with bottom radius \(r/4\) and \(r/2<d(x,y)\le r\), a route with distinct top cells is

\[\begin{array}{rccccc}
\text{level}&\multicolumn{2}{c}{\text{charged to }x}
           &&\multicolumn{2}{c}{\text{charged to }y}\\
r   &&x_r&\longrightarrow& y_r&\\
    &&\uparrow&&\downarrow&\\
r/2 &&x_{r/2}&&y_{r/2}&\\
    &&\uparrow&&\downarrow&\\
r/4 &&x&&y&
\end{array}\]

Here \(x_s\) is the ancestor at level \(s\). A horizontal move is charged at both ends. Even when ancestors coincide, each cell is visited at most twice on a route.

Choose couplings between \(\nu_i,\nu_j\) of optimal cost, again using transposes. Their mean cost on a stationary step of \(Q\) is at most \(C^p E_k\) by (2) and the triangle inequality. Route these couplings, subtract the reverse movements on each graph edge, and average over \(j\) with weights \(Q(i,j)\). This gives an antisymmetric signed flow \(H_i\) of divergence \(\nu_i-\sum_j Q(i,j)\nu_j\) on the leaves and zero on internal vertices. Reversibility gives \(\mathbb E_\pi H_i=0\) on every edge.

For any signed flow \(H\) put

\[ Q_r(H;x)=\rho(C_v)^{-1}\sum_{w\sim v}|H(v,w)|,\quad x\in C_v,\]

using the unique cell at level \(r\) containing \(x\). The endpoint charge and (2) give \(Q_r(H_i;x)\le4A\). Indeed each endpoint distribution gives mass at most \(A\rho(C_v)\) to this cell. The bound on the levels visited also gives

\[             \mathbb E_\pi\int\sum_r r^p Q_r(H_i;x)\,d\rho(x)
                  \le C_1^p E_k .                                  \tag{6}\]

Here \(C_1\) is absolute.

\textbf{Summing the walks.} Let \(\Pi\) denote averaging against \(\pi\). On functions of the label set put

\[             R=\sum_{t\ge1}(Q^t-\Pi).\]

Starting at time one will compensate for the degree of the graph and the density factor \(A\). The operator norm on \(L_1(\pi)\) is \(O(D/k)\). Indeed \(P^D-\Pi\) has row sums of absolute values at most \(1/2\) by total variation. This bounds its \(L_\infty\) norm and by reversibility its \(L_1\) norm. Before time \(D\) use the bound two. For each further complete block of \(D\) steps the norm gains a factor \(1/2\), since \((P^a-\Pi)(P^b-\Pi)=P^{a+b}-\Pi\). Summing in blocks gives the claimed bound. On \(L_{2p}(\pi)\) the norm is at most \(4\xi^{1/p}\). Indeed interpolating the \(L_2\) bound \(\xi^t\) with the \(L_\infty\) bound two gives at most \(2\xi^{t/p}\) for each summand.

Apply \(R\) to \(H_i\) separately on each graph edge, obtaining \(J_i\). Since \(R(I-Q)=Q-\Pi\), the divergence at the leaves is \((Q\nu)_i-\bar\nu\). Apply the \(L_1\) bound directly in (6) for the linear estimate in (5) with \(Q_r(J_i;x)\) in place of \(q_{ir}\). For the second estimate let \(\Delta\le K^C\) be the maximum degree. At each vertex, bound the \(2p\)th power of the sum of absolute values by \(\Delta^{2p-1}\) times the sum of the \(2p\)th powers. The \(L_{2p}\) bound on each edge then gives

\[ \begin{aligned}
 \mathbb E_\pi Q_r(J_i;x)^{2p}
 &\le 4^{2p}\Delta^{2p-1}\xi^2\mathbb E_\pi Q_r(H_i;x)^{2p}\\
 &\le 4^{2p}(4A\Delta)^{2p-1}\xi^2\mathbb E_\pi Q_r(H_i;x).
 \end{aligned}\]

The last coefficient is at most \(c^{2p}/C_1^p\) since \(A,\Delta,1/c\le(eK)^C\) with absolute exponents and \(\xi\le(eK)^{-C_* p}\). Integrate with weights \(r^p\) and apply (6).

\textbf{Returning to the original points.} Orient each edge of \(J_i\) in its positive direction. Replace either end \(v\) by a point chosen from \(\rho\) conditioned on \(C_v\), independently at both ends. The old divergence at each vertex is distributed according to that same law. Internal divergences were zero and leaves are singletons. Thus the new flow still has divergence \(\sigma_i-\bar\nu\). Its moves starting at a vertex of level \(r\) have length \(O(r)\), and their outgoing mass relative to \(\rho(x)\) is at most \(Q_r(J_i;x)\). This proves (5).\end{namedproof}

\section{Stopping at the prescribed mass}\label{sec:4}

\begin{statementblock}{Lemma}{stop}{Stopping at the target measure}

The flows in Lemma \ref{thm:flow} give \(\mathbb E_\pi W_p(\sigma_i,\bar\nu)^p\le C^p (D/k) E_k\).

\end{statementblock}

\begin{namedproof}{Lemma}{stop}{Proof}

A flow could use the same point for far more mass than either measure has there. We will cut paths into segments at a rate that respects both measures. Put \(s_i(x)=\sum_r r q_{ir}(x)\). The estimates in (5) imply

\[        c^{1-p}\mathbb E_\pi\int s_i^p\,d\rho
                       \le C^p(D/k) E_k.                         \tag{7}\]

Indeed pointwise, suppressing \(i,x\), write \(M^p=\sum_r r^p(q_r/c+(q_r/c)^{2p})\). For \(M>0\), radii \(r\le M\) contribute at most \(\sum_{r\le M}\sqrt{Mr}\le4M\) to \(\sum_r r q_r/c\), using the second term. Above \(M\) use \(r\le r^p/M^{p-1}\) and the first term. For \(M=0\) all movements vanish. Thus \(c^{1-p}s_i^p\le 5^p c M^p\). Integrating proves (7) without a factor depending on the number of scales.

For fixed \(i\), cancel cycles by subtracting the minimum mass around each directed cycle until none remain. This preserves divergence and can only lower traffic. Decompose the rest into paths from the positive part of \(\sigma_i-\bar\nu\) to the negative part. For example, add a common source and sink with the prescribed excesses and deficits, and subtract a minimum arc mass along one source-to-sink path at a time. Acyclicity and conservation ensure that every arc is exhausted.

At an internal visit to \(x\) followed by a move of scale \(r\) assign the number

\[         a_r(x)=\min\{1,cr/s_i(x)\},\]

taking one when \(s_i(x)=0\). Lay intervals of these lengths consecutively on a line in path order. Cut at a visit if its half-open interval contains an integer plus a common shift uniform on \([0,1)\). Average over the shift. The probability of cutting there is \(a_r(x)\). Thus the mass of cuts at \(x\) is at most

\[              \rho(x)\sum_r q_{ir}(x)a_r(x)\le c\rho(x).\]

Each cut needs one arrival and one departure at \(x\). Both measures dominate \(c\rho\) by (2), so their common mass pays for all the cuts. Send each segment\textquotesingle s mass directly between its endpoints and keep the unused common mass in place. This is a coupling of \(\sigma_i\) and \(\bar\nu\).

Give the first move of each segment weight one and every later move the weight \(a_r(x)\) at its start. Their sum is at most two since the consecutive intervals at uncut internal visits avoid the shifted integers. By Hölder the \(p\)th power of the segment length is at most \(C^p\) times the sum of \(r^p\) times the corresponding weights to power \(1-p\). For \(p=1\) this is just the triangle inequality. Replacing even the first weight by \(a_r(x)\) can only increase the bound. Thus the cost is at most

\[ \begin{aligned}
 C^p\int\sum_r r^p q_{ir} a_r^{1-p}\,d\rho
 \le C^p\int\left(\sum_r r^p q_{ir}
                  +c^{1-p}s_i^p\right)d\rho .
 \end{aligned}\]

The second term comes from summing \(r q_{ir}(s_i/c)^{p-1}\) where \(a_r<1\). Average and apply (5) and (7), proving the lemma.\end{namedproof}

\begin{namedproof}{Theorem}{spread}{Completion of the proof}

Recall that \(\sigma_i=(Q\nu)_i\). We have \(\mathbb E_\pi W_p(\mu_i,\sigma_i)^p\le C^p E_k\). Indeed draw \(j\) from \(Q(i,\cdot)\), couple \(\mu_i\) to \(\mu_j\) and then use (2) at \(j\). By Lemma \ref{thm:stop} and the triangle inequality, passing through \(\bar\nu\) now bounds the independent moment by \(C^p(D/k)E_k\).

We finish by estimating \(E_h\) for any positive integer \(h\). By the triangle inequality along a stationary path, \(E_h\le h^p E\). For Hilbert ground and \(p\ge2\) we have \(E_h\le (C\sqrt{ph})^p E\) instead. To see this, lift the original walk by moving the current point according to optimal couplings on the edges, using transposes in reverse. The chain on labels and points is reversible. Given a label trajectory the two endpoints have the required marginal laws, so it suffices to bound the \(p\)th moment of the displacement of the point.

Here is the short martingale argument. Write \(Y_j\) for the point and \(b_j\) for its conditional mean next increment given the current state. Subtract the reversed sum of centered increments from the forward sum. The result is \(2(Y_h-Y_0)-b_0+b_h\) by reversibility. Each centered increment has \(L_p\) norm at most \(2E^{1/p}\). For a Hilbert-valued martingale sum, its squared \(L_p\) norm is at most \(p-1\) times the sum of the squared \(L_p\) norms of its increments. Indeed \(\|U+tV\|_{L_p}^2\) has second derivative bounded above by \(2(p-1)\|V\|_{L_p}^2\). Differentiate twice, drop the nonpositive term from the outer power \(2/p\), then use Cauchy-Schwarz and Hölder. At a zero of the norm use the quadratic formula directly. Take \(U\) to be the previous sum and \(V\) the next increment. Conditional centering kills the first derivative at zero, so iteration proves the assertion. This yields the stated bound for \(E_h\).

When \(k\le D\), use \(h=k\) and \(k\asymp m\). If \(k>D\), then \(m\asymp D\). Take \(h=2D\). Write \(u,v\) for the rows of \(P^D\) at \(i,j\). Reversibility and Cauchy-Schwarz give

\[ \frac{P^{2D}(i,j)}{\pi_j}
 =\sum_l\frac{u_lv_l}{\pi_l}
 \ge\left(\sum_l\min\{u_l,v_l\}\right)^2\ge\frac14 .\]

Indeed \(u,v\) have total variation distance at most \(1/2\). The independent moment is therefore at most \(4E_h\). This completes the proof of Theorem \ref{thm:spread}.\end{namedproof}

\section{Changing the transport exponent}\label{sec:5}

The obstruction also gives the exact power needed to pass between two different transport exponents when the target ground is allowed to be any finite-dimensional Euclidean space. Fix \(1<r<p<\infty\). For a map \(F\) from \(\mathcal P_r(\mathbb R^3)\) to \(\mathcal P_p(Y)\) with \(Y\) doubling, write \(\omega(s)\) for the supremum of image distances on pairs at distance at most \(s\), and \(\rho(t)\) for the infimum on pairs at distance at least \(t\).

\begin{statementblock}{Corollary}{modulus}{Changing the transport exponent}

For every \(0<s\le t\),

\[                 \rho(t)\le C(t/s)^{r/p}\omega(s)\]

with an absolute constant, independent even of the doubling constant. Moreover, the source with distances raised to \(r/p\) embeds with distortion arbitrarily close to one into \(\mathcal P_p(\mathbb R^m)\) for some finite \(m\) depending on the exponents and the desired accuracy.

\end{statementblock}

\begin{namedproof}{Corollary}{modulus}{Proof}

To prove the inequality, take a bounded degree expander as above. Let \(k\) be the block length in the proof of Theorem \ref{thm:spread}, determined by \(p\), the doubling constant of \(Y\) and a fixed gap bound. Choose \(\log n\) between \(A k(2t/s)^r\) and \(2A k(2t/s)^r\) for a sufficiently large absolute \(A\). By counting balls, \(D\ge k\) and at least half the pairs have graph distance at least \(k(2t/s)^r\). By the theorem of Andoni, Naor and Neiman at exponent \(r\), and dilation of the ground, place the vertices in the source with distances between \((s/2)(d_G/k)^{1/r}\) and \(s(d_G/k)^{1/r}\). All \(k\)-step pairs are at distance at most \(s\) and at least half the independent pairs are at distance at least \(t\). The block estimate on their images gives

\[ 2^{-1/p}\rho(t)\le C(D/k)^{1/p}\omega(s)
                    \le C'(2t/s)^{r/p}\omega(s).\]

Here \(D\le C\log n\). The argument makes no continuity assumption on \(F\).

In the opposite direction take \(Y\) to be \(\mathbb R^3\) with its distance raised to \(\theta=r/p\). Each coupling has exactly the same integrated cost before taking the root. Thus the identity is an isometry from the powered source onto \(\mathcal P_p(Y)\), including the moment condition. It suffices to embed \(Y\) into Euclidean space and push measures forward. Couplings pull back by the inverse on the image, which is closed by completeness.

The snowflake theorem of \href{https://arxiv.org/pdf/0907.5477\#page=2}{Gottlieb and Krauthgamer} gives distortion at most \(1+\varepsilon\) on every finite subset, in a dimension independent of its size since subsets of \(\mathbb R^3\) have uniformly bounded doubling constant. Exhaust a countable dense set by finite sets containing zero. Normalize the maps to fix zero and be noncontracting with upper constant \(1+\varepsilon\). Every point has bounded images. A diagonal subsequence converges pointwise, and the limit extends by continuity. This proves the embedding claim.\end{namedproof}

\section{How many Euclidean dimensions are necessary?}\label{sec:6}

For fixed \(p>2\), making the ground dimension large enough can restore the square root on some examples. We give an exact threshold in order of magnitude.

\begin{statementblock}{Proposition}{dimension}{The dimension threshold}

For arbitrarily large \(n\) there is a bounded degree regular expander on \(n\) vertices with graph distance \(\delta\) whose square root embeds with absolute constant distortion into \(\mathcal P_p(\mathbb R^d)\) with \(d=O(\log n)\), simultaneously for all \(p>2\). Every such embedding with distortion at most \(A\) satisfies

\[         A\ge c\max\{1,((\log n)/(pd))^{1/2-1/p}\}\]

with an absolute constant. In particular \(d\ge c_p A^{-2p/(p-2)}\log n\).

\end{statementblock}

\begin{namedproof}{Proposition}{dimension}{Proof}

The lower bound holds for every such family, with constants depending only on its degree and gap bounds. Normalize distances to be noncontracting. The independent root mean \(p\)th power distance is at least \(c\sqrt{\log n}\) by counting balls. Euclidean \(d\)-space has doubling constant at most \(5^d\) by packing disjoint balls of one quarter the original radius. Take this bound for \(K\), so \(k\) in the proof of Theorem \ref{thm:spread} is comparable to \(pd\). A walk of \(k\) steps has endpoints at image distance at most \(A\sqrt k\). If \(k\le D\), the block estimate therefore gives

\[             c\sqrt{\log n}\le C(D/k)^{1/p} A\sqrt k .\]

Since \(D\) is comparable to \(\log n\) by the gap and the ball count, this proves the bound. If \(k>D\), use \(A\ge1\).

\textbf{From paths to binary words.} We want graph distance to count the fewest bits one must flip to go from one set of words to another. If every coordinate can be flipped at each step, we get the familiar quotients of the Boolean cube. To keep degree bounded we allow flips only along a walk on a smaller graph. Its girth will control the detours needed to put flips in a valid order.

Take a regular graph \(B\) on \(N\) vertices with fixed degree \(b\ge8\), constant spectral gap for the lazy walk, girth at least \(c\log N\) and diameter at most \(C\log N\). Such families exist by the Ramanujan graph construction of Lubotzky, Phillips and Sarnak, for example with \(b=14\). The diameter bound follows from the gap. Let \(M=bN/2\).

Assign each edge \(e\) a vector \(g_e\) in the binary space \(\mathbb F_2^N\) so that for every \(u\ne0\) and every vertex sign assignment \(\eta\), at least \(M/256\) edges \(e=vw\) satisfy

\[                   (-1)^{u\cdot g_e}\ne\eta_v\eta_w.\]

Indeed choose independent uniform vectors. For fixed \(u,\eta\) the mismatch indicators are independent fair bits. The number of binary words of weight at most \(M/256\) is at most \((256e)^{M/256}\) by the binomial theorem with argument \(1/256\). A union bound over fewer than \(2^{2N}\) choices suffices since \(M\ge4N\).

\textbf{The larger graph expands.} On pairs \((v,q)\) with \(q\in\mathbb F_2^N\) allow steps to \((w,q+g_e)\) for \(e=vw\). This graph has \(n=N2^N\) vertices. Expand functions in the orthogonal characters \((-1)^{u\cdot q}\) of the second coordinate. Each character gives an invariant space. For \(u=0\) we have the original walk. For \(u\ne0\) we must show that for real \(f\) on the vertices of \(B\),

\[           \sum_{e=vw}(f(v)-(-1)^{u\cdot g_e}f(w))^2
                            \ge c b\sum_v f(v)^2.\]

Indeed dividing the left side by \(2b\) gives the quadratic form of identity minus the lazy walk on this space, using counting measure on \(B\).

Write \(a\) for the mean of \(|f|\) and \(V=\sum_v(|f(v)|-a)^2\). The left side dominates the ordinary energy of \(|f|\), hence is at least \(c b V\) by the gap of \(B\). Take \(\eta\) to be the signs of \(f\), choosing either at zero. On mismatch edges the summand is \((|f(v)|+|f(w)|)^2\). Writing the sum inside the square as \(2a\) plus two deviations shows that the energy is also at least \(2a^2 M/256-2bV\). A positive weighted average of the two bounds controls \(b(V+Na^2)\), as required.

\textbf{The measures.} Fix a root \(o\) in \(B\). For a binary word \(x\) on the \(M\) edges let \(\partial x\) indicate the vertices of odd degree among the selected edges, and write \(Gx=\sum_e x_e g_e\). At \((v,q)\) take the uniform measure on the subset of \(\{0,1\}^M\subset\mathbb R^M\) defined by

\[                \partial x=\mathbf e_o+\mathbf e_v,\quad Gx=q.\]

All operations on words are modulo two. Each set is nonempty by projecting a walk from \((o,0)\) in the connected larger graph and recording its edge counts modulo two.

Between \((v,q)\) and \((w,q')\) let \(h\) be the minimum weight of a word with boundary \(\mathbf e_v+\mathbf e_w\) and image \(q+q'\). Every match has Euclidean length at least \(\sqrt h\). Adding a minimum word bijects the two sets at precisely this length. Thus every Wasserstein distance equals \(\sqrt h\).

A shortest path projects to a walk with the required edge parities for some feasible word, so \(h\le\delta\). Conversely a minimum word gives an edge set whose components away from \(v,w\) are Eulerian. Each nonempty such component contains a cycle and so has at least \(c\log N\) edges. If \(v\ne w\), they belong to the same component by parity. Connect each remaining nonempty component to \(v\) by doubling a shortest path in \(B\). This costs at most \(2C\log N\) per component, changes no parity, and also works when \(v=w\) is isolated. An Euler trail from \(v\) to \(w\) now lifts to a path of length at most \(C'h\) between the desired states. This proves the upper bound.

If bounded degree is dropped, one can even achieve isometry. Use a single base vertex with \(M=4N\) loops labeled in \(\mathbb F_2^N\) by the same counting argument. Each nontrivial character changes sign on at least \(M/256\) loops, giving constant gap for the lazy walk. Every word can be read in any order, so \(\delta=h\). At least half the pairs have distance at least \(M/256\) by the same word count. Thus \(D\) is still comparable to \(\log n\), giving the dimension lower bound again.\end{namedproof}

\section{A finer mesh near each label}\label{sec:7}

The constants for a fixed exponent conceal a change at \(p\) of order \(\log n\). We now locate it by matching the block estimate with a construction.

\begin{statementblock}{Theorem}{mesh}{Uniform distortion on expanders}

For a bounded degree regular expander on \(n\) vertices with graph distance \(d_G\), put \(L=\log(en)\). For all \(1<p<\infty\) and \(1/p\le\alpha\le1\), the least distortion of \(d_G^\alpha\) in \(\mathcal P_p(\mathbb R^3)\) is comparable to

\[           \max\{1,(L/p)^{\alpha-1/p}\}.\]

Constants depend only on the degree bound and spectral gap.

\end{statementblock}

\begin{namedproof}{Theorem}{mesh}{Proof}

For the lower bound use the lazy walk, with block length \(k\asymp p\) from the proof of Theorem \ref{thm:spread}. In a noncontracting embedding of distortion \(A\), the independent root moment is at least \(cL^\alpha\) by counting balls. The mixing time \(D\) is comparable to \(L\), by the same count and the spectral gap. The root moment after \(k\) steps is at most \(Ak^\alpha\). For \(k\le D\) the block estimate therefore gives

\[           cL^\alpha\le C(D/k)^{1/p}Ak^\alpha .\]

If \(k>D\), the bound \(A\ge1\) suffices.

For the upper bound we construct an embedding for every finite connected graph of bounded degree. Write \(T=d_G(x,y)\) and \(m=\lfloor p\rfloor\). We achieve distances comparable to

\[          \min\{T^\alpha,m^{\alpha-1/p}T^{1/p}\}.                  \tag{8}\]

This suffices since the expander diameter is \(O(L)\). We adapt the extra particle construction of Andoni, Naor and Neiman. Moving one extra particle by shifting a chain of particles along a path gives the power \(1/p\). We refine the chain close to the extra particle, making short trips cheaper.

Ignore loops and repeated edges. Draw the graph with straight segments in the unit ball of \(\mathbb R^3\). Their lengths and angles between incident segments are bounded below by positive constants depending only on the degree bound. Nonincident segments are disjoint. To do this, greedily color the square of the graph with a bounded number of colors, choose a generic point per color, and perturb each vertex slightly from its color point into general position. Each vertex and any two neighbors have distinct colors. Requiring every four vertices to be affinely independent prevents crossings.

Orient each edge arbitrarily and divide it into \(M\) equal pieces for an integer \(M\) chosen sufficiently large below. Put one common particle at every vertex and at every interior division point. Set

\[    \ell=\lceil m^\alpha\rceil,\qquad
    a_x(e)=\min\{1,(2-d_G(x,e)/m)_+\},\]

using the nearer endpoint for distance to an edge. For label \(x\) add one extra particle at \(x\), and on each piece of edge \(e\) put \(\ell-1\) more particles at fractions \(j a_x(e)/\ell\), \(1\le j<\ell\), from its initial end. Coincidences are allowed. Write \(\mu_x\) for the uniform measure on these \(N\) particles, including multiplicity. Normalize distances by

\[         W(x,y)=[N(\ell M)^{p-1}]^{1/p} W_p(\mu_x,\mu_y).\]

Choose a shortest path from \(x\) to \(y\). If \(T\le m\), then \(a_x=a_y=1\) along it. Shift by one position on this fine mesh, using the extra particle at \(x\) and one particle per interior mesh point to reach the corresponding interior points and the extra particle at \(y\). There are \(T\ell M\) moves of length at most \(2/(\ell M)\), costing at most \(2T^{1/p}\) in normalized root distance. If \(T>m\), shift instead on the common coarse mesh with \(TM\) moves of length at most \(2/M\), costing at most \(2\ell^{1-1/p}T^{1/p}\).

Match all unused particles by their indices. Only \(C^m\) edges can change by the degree bound, and each has at most \(\ell M\) changing particles moving by at most \(2\min(T/m,1)/M\). Since \(m\le p\), their normalized root cost is at most

\[          C \ell\min(T/m,1)\le C\min(T,m)^\alpha ,\]

using \(\ell\le 2m^\alpha\). This proves the upper bound in (8) for \(W\), since \(\ell^{1-1/p}\asymp m^{\alpha-1/p}\) by \(m^{1/p}\le2\).

For \(T\ge8m\) put the potential

\[              f(z)=\min\{T-4m,(d_G(x,z)-2m)_+\}\]

on vertices and extend linearly along each segment. Every edge where \(a_x>0\) or \(a_y>0\) has both endpoints within \(2m\) of the corresponding vertex, so \(f\) is constant there. Thus the difference of potential sums between the two configurations comes entirely from the extra particle and equals \(T-4m\) in absolute value.

For any two particle locations \(u,v\) in the two configurations,

\[             |f(u)-f(v)|\le C^p M^{p-1}\|u-v\|^p .\]

Indeed on a nonconstant segment all particles lie on the coarse mesh and the potential changes by at most one over the segment. Different values on one segment therefore require a parameter difference of at least \(1/M\). On incident segments use the two parameters measured from the common vertex. Their sum bounds the potential difference, is at least \(1/M\) for different values, and is at most \(C\|u-v\|\) by the angle and length bounds. For nonincident segments choose \(M\) large enough that \(M^{p-1}\) times the \(p\)th power of their minimum separation dominates the graph diameter. This is possible since \(p>1\) and one \(M\) works for all pairs.

Integrating over any coupling gives \(C^p M^{p-1}N W_p(\mu_x,\mu_y)^p\ge T-4m\). Hence \(W(x,y)\gtrsim m^{\alpha-1/p}T^{1/p}\) for \(T\ge8m\).

Finally take the \(\ell_p\) sum with the scalar coordinates

\[          x\longmapsto (m^\alpha-d_G(x,z)^\alpha)_+\]

over vertices \(z\). Their combined distance is comparable to \(\min(T,m)^\alpha\). Indeed each difference is at most this, equality holds at \(z=x\), and there are at most \(C^m\) nonzero differences. This supplies the lower bound in (8) when \(T<8m\). To realize the sum in the same ground space, use a separate cluster for each coordinate represented by a point mass, and one for the normalized measures. Give all clusters equal mass and dilate each by the inverse \(p\)th root of that mass. Translate the finitely many clusters so that all distances between clusters exceed every distance within a cluster. Any crossing mass in a coupling can be rematched within each cluster at lower cost since the incoming and outgoing amounts agree there. Thus the sum is realized exactly.\end{namedproof}